\documentclass[11pt]{article}
\usepackage{amsmath}
\usepackage{amsthm}
\usepackage{amssymb}
\usepackage[a4paper, hmargin=3.5cm, vmargin=4cm]{geometry}

\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{enumerate}
\usepackage{etoolbox}

\patchcmd{\section}{\scshape}{\bfseries}{}{}

\newcommand{\R}{{\mathbb{R}}}
\newcommand{\Q}{{\mathbb{Q}}}
\newcommand{\N}{{\mathbb{N}}}
\newcommand{\Z}{{\mathbb{Z}}}

\DeclareMathOperator{\Hom}{Hom}
\newcommand{\Csg}{\mathbf{Csg}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{question}[theorem]{Question}

\theoremstyle{remark}
\newtheorem{example}[theorem]{Example}

\begin{document}

\title{Divisibility and additive functionals \\ on commutative semigroups}
\author{Contributors: Xiangyu Liu\footnote{PhD student, Daniel J. Epstein Department of Industrial and Systems Engineering, University of Southern California, Los Angeles, CA 90089, USA. \textbf{Email: }\texttt{xliu1932@usc.edu}} \and Colin Tan\footnote{\textbf{Email: }\texttt{2601203i@student.tp.edu.sg}}}
\date{December 2026 (AI draft)}
\maketitle
\begingroup
\renewcommand{\thefootnote}{}
\footnotetext{\textbf{Keywords:} additive functional, archimedean semigroup, commutative semigroup, divisibility, extraction degree, normal element, semigroup homomorphism.}
\footnotetext{\textbf{2020 Mathematics Subject Classification:} 20M14, 06F05, 46A22.}
\endgroup


\begin{abstract}
We compare the relative \lq\lq magnitudes\rq\rq\ of two elements $x$ and $y$ in a commutative semigroup $S$, written additively, in two ways. Say that $x$ divides $y$ in $S$ if $x + z = y$ for some $z \in S$. The first way is to take the supremum of $m/n$ over all $m, n \in \N$ such that $mx$ divides $ny$. The second way is to take the minimum of $f(y)$ over all semigroup homomorphisms $f : S \to [0, \infty]$ with $f(x) \ge 1$. We show that these two values are equal. When $S$ belongs to certain subclasses of commutative semigroups, we recover results of Kobayashi, Goodearl--Handelman, Krause, Chapman--Halter-Koch--Krause and Garc\'ia-S\'anchez--Krause--Llena. Our proof is a deduction from a 1938 theorem of Tarski on measure functions (\emph{Ma{\ss}funktionen}). As an application, suppose that $S$ is archimedean and root closed. Under these hypotheses, we show that, if $f(x) < f(y)$ for every semigroup homomorphism $f : S \to (0, \infty)$, then $x$ divides $y$.
\end{abstract}

\section{Main lemma} \label{sec: intro}

Let $S$ be a commutative semigroup, written additively. Say that $x$ \emph{divides} $y$ in $S$, and write $x \mid y$, if $x + z = y$ for some $z \in S$. This notation is used by Kobayashi \cite[\S 6]{Kobayashi1973}. For example, when $S$ is $\N := \{1, 2, 3, \dots\}$ under addition, divisibility coincides with the strict ordering $<$.

We may attempt to compare the \lq\lq magnitudes\rq\rq\ of any two elements $x, y \in S$ with respect to the divisibility relation. Quantify this comparison by defining
\begin{equation} \label{eq: rate}
\lambda_S(x, y) = \lambda(x, y) := \sup \left\{ \frac{m}{n} \in \Q : m, n \in \N, \text{ and } \ mx \mid ny \right\} \in [0, \infty].
\end{equation}
When $S$ is a cancellative commutative monoid, Krause referred to this quantity as the \emph{extraction degree} (\emph{Extraktionsgrad}) \cite[pp.\ 169--170]{Krause1982}. The notations $\lambda_S(x, y)$ and $\lambda(x, y)$ are found in Chapman--Halter-Koch--Krause \cite[p.\ 358]{ChapmanHalterKochKrause2002}. Typically, we omit the subscript $S$ if $S$ is understood. When $S$ is a commutative monoid preordered by its divisibility relation, Coecke--Fritz--Spekkens later referred to this quantity as the \emph{conversion rate} from $y$ to $x$ \cite[Definition 5.5]{CoeckeFritzSpekkens2016}.

For example, take $S = \N$. Then $\lambda_\N(x, y) = y/x$ for all $x, y \in \N$, since $mx \mid ny$ if and only if $m/n < y/x$. Note that, in this example, the supremum on the right-hand side of \eqref{eq: rate} is not attained for any $x, y\in \N$.

Another way to compare the \lq\lq magnitudes\rq\rq\ of $x, y\in S$ is to compare their values upon taking an additive functional on $S$. 
By a \emph{functional} on $S$, we mean a function from $S$ to a subset of the extended real numbers. Typically, the codomain of a functional is either $[-\infty, \infty)$, $[0, \infty]$, $[0, \infty)$, or $(0, \infty)$. With the conventions $a + \infty = \infty$ for $a \in (-\infty, \infty]$ and $b + (-\infty) = -\infty$ for $b\in[-\infty, \infty)$, suppose that $T \subset [-\infty, \infty]$ contains at most one of $\pm\infty$ and is closed under addition.  
Then a functional $f : S \to T$ is said to be \emph{additive} if $f(s + s') = f(s) + f(s')$ for all $s, s' \in S$, i.e.\ if $f$ is a semigroup homomorphism to $(T, +)$. 
Semigroup homomorphisms always preserve divisibility. Upon taking $f$, we may then compare $f(x)$ and $f(y)$ as extended real numbers.

These two ways of comparing \lq\lq magnitudes\rq\rq\ are related via the following lemma, involving additive functionals to $[0, \infty]$. Note that the divisibility relation on $[0, \infty]$ is the weak ordering $\le$.
\begin{lemma}
\label{lem: minimax}
Let $S$ be a commutative semigroup. For any two elements $x, y \in S$, there exists an additive functional $f : S \to [0, \infty]$ with $f(x) \ge 1$ such that
\begin{equation} \label{eq: minimax}
f(y) = \lambda(x, y).
\end{equation}
\end{lemma}
The additive functional $f$ whose existence is guaranteed by Lemma \ref{lem: minimax} is optimal in the following sense. 
Let $g : S \to [0, \infty]$ be any other additive functional with $g(x) \ge 1$. Then, for any pair of natural numbers $m, n \in \N$, if 
$mx \mid ny$ in $S$, then $m \le m g(x) = g(mx) \le g(ny) = ng(y)$ and hence $g(y) \ge m/n$. Thus $g(y) \ge \lambda(x, y)$. Therefore $f$ minimises the value at $y$ among all additive functionals to $[0, \infty]$ whose value at $x$ is at least $1$.

Lemma \ref{lem: minimax} is a known result for several subclasses of commutative semigroups. Specialising $S$ to almost power-joined $\mathfrak{N}$-semigroups recovers part of Kobayashi \cite[Theorem 3]{Kobayashi1973}. Specialising $S$ to positive cones of directed abelian groups, and $x$ to strong units, recovers part of Goodearl--Handelman \cite[Lemma 4.1 (c)]{GoodearlHandelman1976}. Specialising $S$ to the nonzero elements of a Krull domain under multiplication recovers part of Krause \cite[p.\ 171]{Krause1982}. Specialising $S$ to inside factorial monoids recovers part of Chapman--Halter-Koch--Krause \cite[Lemma 2]{ChapmanHalterKochKrause2002}. Specialising $S$ to affine semigroups recovers part of Garc\'ia-S\'anchez--Krause--Llena \cite[proof of Lemma 12]{GarciaSanchezKrauseLlena2023}.

Lemma \ref{lem: minimax} is an existence result which holds for an arbitrary commutative semigroup. We shall deduce Lemma \ref{lem: minimax} from an existence theorem of Tarski \cite[Satz 1.66]{Tarski1938} for commutative semigroups involving additive functionals to $[0, \infty)$, which we shall recall as Theorem \ref{prop: Tarski} below. Lemma \ref{lem: minimax} could also be deduced from each of the following available results about commutative semigroups:
\begin{enumerate}[(i)]
\item an extension theorem of Ross for homomorphisms from commutative semigroups to $[0, 1]$ under multiplication \cite[p.\ 582]{Ross1959};
\item an existence theorem of Kaufman for  commutative semigroups on the interpolation of functionals to $[-\infty, \infty)$ \cite[p.\ 269]{Kaufman1966}; 
and
\item a lemma of Blackadar--R{\o}rdam for preordered semigroups with an order unit \cite[Lemma 2.8]{BlackadarRordam1992}.
\end{enumerate}
(Another proof of Lemma \ref{lem: minimax} could be obtained via any one of the following: the Hahn--Banach Extension Theorem for real vector spaces \cite[pp.\ 226--227]{Banach1929}, a theorem of Eidelheit  for real normed spaces \cite[p.\ 105]{Eidelheit1936}, a lemma of Goodearl--Handelman for directed abelian groups with a strong unit \cite[Lemma 4.1 (c)]{GoodearlHandelman1976}, 
a result of Wehrung for positively (pre)ordered monoids \cite[Example 3.10]{Wehrung1992}, and a theorem of Fritz for (partially) ordered commutative monoids with a generating pair \cite[Theorem 8.24]{Fritz2017}.)
We have chosen to present the deduction of Lemma \ref{lem: minimax} from Tarski's theorem \cite[Satz 1.66]{Tarski1938}, because Tarski's theorem is a result about commutative semigroups, and is the oldest such result mentioned above. 

\section{Proof of Lemma \ref{lem: minimax} from a theorem of Tarski} \label{sec: minimax}

We state some properties of the divisibility binary relation ${} \mid {}$ on a general commutative semigroup $S$. 
First, the divisibility relation on $S$ is transitive. Second, the divisibility relation on $S$ is \emph{translation-invariant} in the sense that $x \mid y$ in $S$ implies $x + z \mid y + z$ for all $z \in S$. Third, every element $x \in S$ is \emph{positive} with respect to the divisibility relation in the sense that $y \mid y + x$ for all $y \in S$.
This definition of positivity for elements in a commutative semigroup with respect to some translation-invariant transitive binary relation is found in R{\o}rdam \cite[\S 3]{Rordam2004}.

We now recall a theorem of Tarski. 
For $a, b \in S$, write $a \le b$ if $a = b$ or $a \mid b$. Tarski made the following definition:

\begin{definition}[{\cite[Definition 1.9]{Tarski1938}}]
An element $y$ in a commutative semigroup $S$ is \emph{normal} if there is no $k \in \N$ with $(k + 1)y \le ky$.
\end{definition}

Equivalently, $y \in S$ is normal if and only if $my \le ny$ implies $m \le n$ for all $m, n \in \N$ (see Tarski \cite[Korollar 1.10]{Tarski1938}).
For example, every element of $\N$ is normal. On the other hand, no idempotent of a commutative semigroup is normal.

Following R{\o}rdam \cite[\S 3]{Rordam2004}, write $x \propto y$ if $x \mid ny$ for some $n \in \N$. For example, $x \propto y$ for all $x, y \in \N$. For fixed $y \in S$, write 
\begin{equation}
\{ s \propto y \} := \{ s \in S : s \propto y \} \subseteq S,
\end{equation}
which is a subsemigroup of $S$. Indeed, $s + t \propto y$ if and only if $s \propto y$ and $t \propto y$, for all $s,t\in S$.

Tarski considered \emph{Ma{\ss}funktionen} (i.e.\ measure functions) on $\{ s \propto y \}$ with unit $y$. By \cite[Korollar 1.19]{Tarski1938}, these Ma{\ss}funktionen are exactly the additive functionals $f : \{ s \propto y \} \to [0, \infty)$ that satisfy $f(y) = 1$. When $y$ is normal and $x \propto y$, he determined the closed interval of all values $f(x)$, over these additive functionals.  We recall the part of Tarski's theorem which says that the right endpoint is attained.

\begin{theorem}[{Tarski \cite[Satz 1.66]{Tarski1938}}] \label{prop: Tarski}
Let $S$ be a commutative semigroup. For all $x, y \in S$, if $y$ is normal and $x \propto y$, then there is some additive functional $f : \{ s \propto y \} \to [0, \infty)$ with $f(y) = 1$ such that
\begin{equation} \label{eq: outer}
f(x) = \inf \left\{ \frac{k - \ell}{m} : k, \ell, m \in \N, \text{ and } \ell y + mx \le ky \right\}.
\end{equation}
\end{theorem}

\begin{proof}[Proof of Lemma \ref{lem: minimax} from Theorem \ref{prop: Tarski}]
Let $x, y \in S$ be given. We have shown after Lemma \ref{lem: minimax} that $f(y) \ge \lambda(x, y)$ for every additive functional $f : S \to [0, \infty]$ with $f(x) \ge 1$. Hence we only need to find such a functional $f$ with $f(y) \le \lambda(x, y)$. If $\lambda(x, y) = \infty$, then let $f$ be the constant functional $\infty$. From now onwards, suppose that $\lambda(x, y) < \infty$.

\textbf{Case 1: Suppose that $x \not\propto y$.} Let $f(s) := 0$ if $s \propto y$, and let $f(s) := \infty$ otherwise. Then $f$ is additive, because $s + t \propto y$ if and only if $s \propto y$ and $t \propto y$. Moreover, $f(x) = \infty$ and $f(y) = 0$.

\textbf{Case 2: Suppose that $x \propto y$.} Say $x \mid ny$. Then $\lambda(x, y) \ge 1/n > 0$.

To apply Theorem \ref{prop: Tarski}, we first show that $y$ is normal. Indeed, if $(k + 1)y \le ky$ for some $k \in \N$, then $(k + j)y \le ky$ for all $j \in \N$ by induction on $j$, so that
\begin{equation}
mx \mid mny \mid (k + mn)y \le ky
\end{equation}
for all $m \in \N$. Hence $\lambda(x, y) \ge m/k$ for all $m \in \N$, so that $\lambda(x, y) = \infty$. Since we have supposed that $\lambda(x, y) < \infty$, the element $y$ is normal.

By Theorem \ref{prop: Tarski}, there is some additive functional $g : \{ s \propto y \} \to [0, \infty)$ with $g(y) = 1$ such that $g(x)$ is given by (\ref{eq: outer}). We claim that $g(x) \ge 1/\lambda(x, y)$. To this end, let $k, \ell, m \in \N$ be given which satisfy $\ell y + mx \le ky$. Then $\ell y \mid ky$, so that $\ell \le k$, because $y$ is normal. By induction on $N$, we get
\begin{equation}
\ell y + Nmx \le (\ell + N(k - \ell))y
\end{equation}
for all $N \in \N$. Hence $Nmx \mid (\ell + N(k - \ell))y$, so that $Nm \le (\ell + N(k - \ell)) \lambda(x, y)$. Dividing by $N$ and letting $N$ tend to $\infty$, we get $m \le (k - \ell) \lambda(x, y)$, i.e.\ $(k - \ell)/m \ge 1/\lambda(x, y)$. Taking the infimum over all such $k, \ell, m$, we get $g(x) \ge 1/\lambda(x, y)$, as claimed.

In particular, $g(x) > 0$. Let $f(s) := g(s)/g(x)$ if $s \propto y$, and let $f(s) := \infty$ otherwise. As in Case 1, $f$ is additive. Moreover, $f(x) = 1$ and $f(y) = 1/g(x) \le \lambda(x, y)$.
\end{proof}

\section{Detecting divisibility via additive functionals to $(0, \infty)$} \label{sec: archimedean}

A consequence of Lemma \ref{lem: minimax} is that every archimedean commutative semigroup $S$ admits enough additive functionals to $(0, \infty)$ to detect the divisibility relation of $S$ up to a natural number multiple (see Lemma \ref{prop: archimedeanCase} below).

Recall that semigroup homomorphisms preserve divisibility. So if $x \mid y$ in a commutative semigroup $S$, then $f(x) < f(y)$ for every additive functional $f : S \to (0, \infty)$, because the divisibility relation on $(0, \infty)$ is the strict ordering. We ask the following converse question:
\begin{question} \label{que: converse}
Let $S$ be a commutative semigroup. Suppose we desire that, for all $x, y \in S$, if $f(x) < f(y)$ for every additive functional $f : S \to (0, \infty)$, then $x \mid y$. Which commutative semigroups $S$ possess this desired property?
\end{question}

\begin{example} \label{ex: quadrant}
Let $S = [0, \infty)^2 \setminus \{(0, 0)\}$ under addition. For all $x, y \in S$, if $f(x) < f(y)$ for every additive functional $f : S \to (0, \infty)$, then $x \mid y$.
\end{example}

\begin{proof}
Let $x = (x_1, x_2)$ and $y = (y_1, y_2)$ in $S$ be given which satisfy $f(x) < f(y)$ for every additive functional $f : S \to (0, \infty)$. In particular, as $(u, v) \mapsto u + \varepsilon v : S \to (0, \infty)$ is an additive functional for every $\varepsilon > 0$, we have $x_1 + \varepsilon x_2 < y_1 + \varepsilon y_2$. Hence $x \neq y$. Letting $\varepsilon \downarrow 0$, we get $x_1 \le y_1$. By symmetry, $x_2 \le y_2$. Therefore $y - x \in S$, so that $x \mid y$.
\end{proof}

Note that $S = [0, \infty)^2 \setminus \{(0, 0)\}$ has the following property: for all $x, y \in S$ and $n \in \N$, if $nx \mid ny$, then $x \mid y$. Extending the usual definition for cancellative commutative monoids, we make the following definition.

\begin{definition} \label{def: root closed}
A commutative semigroup $S$ is \emph{root closed} if $nx \mid ny$ implies $x \mid y$ for all $x, y \in S$ and $n \in \N$.
\end{definition}

Recall that a cancellative commutative monoid $M$ is \emph{root closed} if $nz \in M$ implies $z \in M$ for all $n \in \N$ and all $z$ in the abelian group of fractions of $M$ (see e.g.\ Loper--Oman--Werner \cite{LoperOmanWerner2015}). Definition \ref{def: root closed} coincides with the usual definition when $S$ is a cancellative commutative monoid.
Returning to commutative semigroups, $\N$ is an example of a root-closed commutative semigroup. On the other hand, the commutative semigroup $\N \setminus \{1\} = \{2, 3, 4, \dots\}$ is not root closed, since $7 \cdot 2 \mid 7 \cdot 3$ yet $2 \nmid 3$ in $\N \setminus \{1\}$. 

\begin{lemma} \label{lem: necessary}
Let $S$ be a commutative semigroup. Suppose that, for all $x, y \in S$, if $f(x) < f(y)$ for every additive functional $f : S \to (0, \infty)$, then $x \mid y$. Then $S$ is root closed.
\end{lemma}

\begin{proof}
Suppose that, for all $x, y \in S$, if $f(x) < f(y)$ for every additive functional $f : S \to (0, \infty)$, then $x \mid y$.

We wish to show that $S$ is root closed. To this end, let $x, y \in S$ and $n \in \N$ be given which satisfy $nx \mid ny$. Then, for every additive functional $f : S \to (0, \infty)$, we have $nf(x) = f(nx) < f(ny) = nf(y)$ and hence $f(x) < f(y)$. Thus by our hypothesis, $x \mid y$. Therefore $S$ is root closed.
\end{proof}

So being root closed is necessary for the desired property of Question \ref{que: converse}. However, being root closed is not sufficient, as we shall see in Example \ref{ex: zero} below. We proceed to show in a few steps that the conjunction of being archimedean and being root closed is sufficient.

Recall from \S \ref{sec: minimax} the binary relation $x \propto y$ defined as $x \mid ny$ for some $n \in \N$.

\begin{definition}
A commutative semigroup $S$ is said to be \emph{archimedean} if $x \propto y$ for all $x, y \in S$.
\end{definition}
Tamura used this name to refer to commutative semigroups with the above property \cite{Tamura1966}.
For example, the \emph{Axiom of Archimedes} says that $(0, \infty)$ is archimedean. Other archimedean commutative semigroups include $\N$ and $\N \setminus \{1\} = \{2, 3, 4, \dots\}$. For a non-example, $\N \cup \{0\} = \{0, 1, 2, \dots\}$ is not archimedean since $1\not\propto 0$.

\begin{proposition} \label{lem: image}
The image of every additive functional $f : S \to [0, \infty]$ on an archimedean commutative semigroup $S$ is contained in $(0, \infty)$, unless $f$ is the constant functional $0$ or the constant functional $\infty$.
\end{proposition}

\begin{proof}
Suppose that $f$ is neither the constant functional $0$ nor the constant functional $\infty$. Then there are $x, y \in S$ with $f(x) > 0$ and $f(y) < \infty$. Therefore, for each given $s \in S$, using the archimedean property of $S$ to obtain $m, n\in \N$ such that $x \mid ns \mid my$, we have $0 < f(x) \le nf(s) \le m f(y) < \infty$, so that $f(s) \in (0, \infty)$ indeed.
\end{proof}

For archimedean commutative semigroups, Lemma \ref{lem: minimax} leads to the following obstruction.

\begin{lemma} \label{prop: archimedeanCase}
Let $S$ be a commutative semigroup. Suppose that $S$ is archimedean. If $x, y \in S$ satisfy $mx \nmid my$ for all $m \in \N$, then there is some additive functional $f : S \to (0, \infty)$ such that $f(x) \ge f(y)$.
\end{lemma}

\begin{proof}
Suppose that $S$ is archimedean. Let $x, y \in S$ be given which satisfy $mx \nmid my$ for all $m \in \N$. We wish to find some additive functional $f : S \to (0, \infty)$ with $f(x) \ge f(y)$.

First, we show that $\lambda(x, y) \le 1$. To this end, let $m, n \in \N$ be given with $m > n$. Then $(m - n)y \in S$. If $mx \mid ny$, then by translation invariance and the positivity of $(m - n)y$ with respect to the divisibility relation, 
\begin{equation}
mx \mid mx + (m - n)y \mid ny + (m - n)y = my,
\end{equation}
and hence $mx \mid my$. However, $mx \nmid my$ by hypothesis. Thus $mx \nmid ny$ whenever $m > n$. Therefore $mx \mid ny$ only if $m \le n$, so that $\lambda(x, y) \le 1$.

Thus Lemma \ref{lem: minimax} gives an additive functional $f : S \to [0, \infty]$ such that $f(y) = \lambda(x, y) \le 1 \le f(x)$. In particular, $f$ is neither constantly $0$ nor constantly $\infty$, hence by Proposition \ref{lem: image}, the image of $f$ is contained in $(0, \infty)$, so $f$ is the required functional to $(0, \infty)$ with $f(y) \le f(x)$.
\end{proof}


\begin{theorem} \label{cor: archimedean root closed}
Let $S$ be a commutative semigroup. Suppose that $S$ is archimedean and root closed. For all $x, y\in S$, 
if $f(x) < f(y)$ for every additive functional $f : S \to (0, \infty)$,
then $x \mid y$.
\end{theorem}

\begin{proof}
Suppose that $S$ is archimedean and root closed. We will prove the contrapositive. Let $x, y \in S$ be given which satisfy $x \nmid y$. Since $S$ is root closed, $mx \nmid my$ for all $m \in \N$. By Lemma \ref{prop: archimedeanCase}, there is some additive functional $f : S \to (0, \infty)$ such that $f(x) \ge f(y)$.
\end{proof}

(Theorem \ref{cor: archimedean root closed} may also be deduced from the special case of a result of Ortega--Perera--R{\o}rdam \cite[Proposition 2.1]{OrtegaPereraRordam2012} for commutative semigroups equipped with the divisibility relation.)

Specialising Theorem \ref{cor: archimedean root closed} to uniquely divisible, archimedean, idempotent-free, cancellative commutative semigroups recovers \cite[Theorem 1]{TanArxivNote}, as uniquely divisible commutative semigroups are root closed. Here, a commutative semigroup $S$ is \emph{uniquely divisible} if, for all $x \in S$ and $n \in \N$, there is a unique $z \in S$ with $nz = x$ (see Brown--LaTorre \cite{BrownLaTorre1966}).

Neither hypothesis in Theorem \ref{cor: archimedean root closed} can be dropped.

\begin{example} \label{ex: zero}
There exist a root-closed commutative semigroup $S$ and elements $x, y \in S$ such that $x \nmid y$, yet $f(x) < f(y)$ for every additive functional $f : S \to (0, \infty)$.
For example, $S = \N \cup \{0\}$ under addition, with $(x, y) = (1, 0)$.
\end{example}

\begin{proof}
Suppose that $nx \mid ny$ for some $n \in \N$ and some $x, y \in S$. Then $nx \le ny$, hence $x \le y$, i.e.\ $x \mid y$. Therefore $S$ is root closed.

Note that $1 \nmid 0$ in $S$. However, $f(1) < f(0)$ holds vacuously for every additive functional $f : S \to (0, \infty)$, because $S$ has no additive functionals to $(0, \infty)$, due to the idempotent $0 \in S$.
\end{proof}

\begin{example} \label{ex: gaps}
There exist an archimedean commutative semigroup $S$ and elements $x, y \in S$ such that $x \nmid y$, yet $f(x) < f(y)$ for every additive functional $f : S \to (0, \infty)$.
For example, $S = \N \setminus \{1\}$ under addition, with $(x,y) = (2, 3)$.
\end{example}

\begin{proof}
We have $2 \nmid 3$ in $S$, since $3 - 2 \notin S$. However, every additive functional $f : S \to (0, \infty)$ satisfies $3f(2) = f(6) = 2f(3)$, hence $f(2) = (2/3) f(3) < f(3)$. 
\end{proof}

Finally, Example \ref{ex: quadrant} shows that a commutative semigroup can have the desired property of Question \ref{que: converse}, yet is not archimedean. Indeed, $(1, 0) \not\propto (0, 1)$ in ${[0, \infty)^2 \setminus \{(0, 0)\}}$.

\paragraph{Acknowledgements and AI disclosure.} We thank Mark Kambites, Alex Ravsky \cite{RavskyMO} and Salvo Tringali \cite{TringaliMO} for discussion and help over private communication and MathOverflow. We also thank the SAIR Foundation for granting access to their Open Math Model initiative. AI has been heavily used throughout the research process, including ChatGPT, Claude, and Gemini. This AI draft is meant to be put on Hexagon and serves as an initial Version 2 of \cite{TanArxivNote}. Hopefully, a more publication-ready update of this draft will become the actual Version 2 of \cite{TanArxivNote} on arXiv.

\paragraph{Ending remarks by the second contributor.} This entire paper arose from my attempt to understand a result of Effros--Handelman--Shen \cite[Theorem 1.4]{EffrosHandelmanShen1980}, in the formulation given in Burgdorf--Scheiderer--Schweighofer \cite[Theorem 2.5]{BurgdorfScheidererSchweighofer2012}. I believe that an \lq\lq understanding\rq\rq\ of a theorem ought not to be a vague feeling of certainty, but rather be articulated as an actual mathematical statement. I articulated my understanding of Effros--Handelman--Shen's theorem initially as \cite[Theorem 1]{TanArxivNote} and now as Theorem \ref{cor: archimedean root closed} above, from which \cite[Theorem 2.5]{BurgdorfScheidererSchweighofer2012} follows by tensoring with $\Q$ and applying the Krein--Milman Theorem.

Over time, AI gave many proofs of Theorem \ref{cor: archimedean root closed}, leading me through the literature on ordered structures, $C^*$-algebras, ring theory, functional analysis and convex geometry, eventually all the way back to Tarski's work in measure theory. The presentation in this paper is a deduction from Tarski's theorem \cite[Satz 1.66]{Tarski1938} that passes through the intermediate Lemma \ref{lem: minimax}.

The incredible literature review at the end of \S \ref{sec: intro} lists nine results that all imply Lemma \ref{lem: minimax} (see Table \ref{tab: results}). 
According to AI, Lemma \ref{lem: minimax} and these nine results are equivalent over Zermelo--Fraenkel set theory to the Hahn--Banach Extension Theorem, and so are actually weak choice principles.
But that equivalence must be left as a story for another time. \hfill \mbox{---Colin Tan}


\begin{table}[h!]
\centering
\caption{Work of mathematicians from which Lemma \ref{lem: minimax} could be deduced} \label{tab: results}

\medskip
\begin{tabular}{lll}
\textbf{Mathematicians} & \textbf{Year} & \textbf{Topic} \\ \hline
Banach & 1929 & functional analysis \\
Eidelheit & 1936 & convex geometry \\
Tarski & 1938 & measure theory \\
Ross & 1959 & semigroup theory \\
Kaufman & 1966 & functional analysis \\
Goodearl--Handelman & 1976 & ring theory \\
Blackadar--R{\o}rdam & 1992 & $C^*$-algebras \\
Wehrung & 1992 & ordered structures \\
Fritz & 2017 & ordered structures
\end{tabular}
\end{table}


\begin{thebibliography}{99}

\bibitem{Banach1929}
Banach, S.:
Sur les fonctionnelles lin\'eaires. II.
\textit{Studia Math.} \textbf{1} (1929), 223--239.

\bibitem{BlackadarRordam1992}
Blackadar, B.; R{\o}rdam, M.:
Extending states on preordered semigroups and the existence of quasitraces on $C^*$-algebras.
\textit{J. Algebra} \textbf{152} (1992), no. 1, 240--247.

\bibitem{BrownLaTorre1966}
Brown, D. R.; LaTorre, J. G.:
A characterization of uniquely divisible commutative semigroups.
\textit{Pacific J. Math.} \textbf{18} (1966), no. 1, 57--60.

\bibitem{BurgdorfScheidererSchweighofer2012}
Burgdorf, S.; Scheiderer, C.; Schweighofer, M.:
Pure states, nonnegative polynomials and sums of squares.
\textit{Comment. Math. Helv.} \textbf{87} (2012), no. 1, 113--140.

\bibitem{ChapmanHalterKochKrause2002}
Chapman, S. T.; Halter-Koch, F.; Krause, U.:
Inside factorial monoids and integral domains.
\textit{J. Algebra} \textbf{252} (2002), no. 2, 350--375.

\bibitem{CoeckeFritzSpekkens2016}
Coecke, B.; Fritz, T.; Spekkens, R. W.:
A mathematical theory of resources.
\textit{Inform. and Comput.} \textbf{250} (2016), 59--86.

\bibitem{EffrosHandelmanShen1980}
Effros, E. G.; Handelman, D. E.; Shen, C. L.:
Dimension groups and their affine representations.
\textit{Amer. J. Math.} \textbf{102} (1980), no. 2, 385--407.

\bibitem{Eidelheit1936}
Eidelheit, M.:
Zur Theorie der konvexen Mengen in linearen normierten R\"aumen.
\textit{Studia Math.} \textbf{6} (1936), 104--111.

\bibitem{Fritz2017}
Fritz, T.:
Resource convertibility and ordered commutative monoids.
\textit{Math. Structures Comput. Sci.} \textbf{27} (2017), no. 6, 850--938.

\bibitem{GarciaSanchezKrauseLlena2023}
Garc\'ia-S\'anchez, P. A.; Krause, U.; Llena, D.:
Factorization in monoids by stratification of atoms and the Elliott problem.
\textit{Quaest. Math.} \textbf{46} (2023), no. 6, 1195--1219.

\bibitem{GoodearlHandelman1976}
Goodearl, K. R.; Handelman, D.:
Rank functions and $K_0$ of regular rings.
\textit{J. Pure Appl. Algebra} \textbf{7} (1976), no. 2, 195--216.



\bibitem{Kaufman1966}
Kaufman, R.:
Interpolation of additive functionals.
\textit{Studia Math.} \textbf{27} (1966), 269--272.

\bibitem{Kobayashi1973}
Kobayashi, Y.:
Homomorphisms on $\mathfrak{N}$-semigroups into $\R_+$ and the structure of $\mathfrak{N}$-semigroups.
\textit{J. Math. Tokushima Univ.} \textbf{7} (1973), 1--20.

\bibitem{Krause1982}
Krause, U.:
Eindeutige Faktorisierung ohne ideale Elemente.
\textit{Abh. Braunschweig. Wiss. Ges.} \textbf{33} (1982), 169--177.

\bibitem{LoperOmanWerner2015}
Loper, K. A.; Oman, G.; Werner, N. J.:
The axiomatizability of the class of root closed monoids.
\textit{Semigroup Forum} \textbf{91} (2015), 737--740.

\bibitem{OrtegaPereraRordam2012}
Ortega, E.; Perera, F.; R{\o}rdam, M.:
The corona factorization property, stability, and the Cuntz semigroup of a $C^*$-algebra.
\textit{Int. Math. Res. Not. IMRN} \textbf{2012}, no. 1, 34--66.

\bibitem{RavskyMO}
Ravsky, A.:
Characterisation of minimal elements in based $\mathfrak{N}$-semigroups in terms of homomorphisms to the positive reals.
MathOverflow. URL: \texttt{https://mathoverflow.net/q/499762} (version: 2025-08-30).

\bibitem{Rordam2004}
R{\o}rdam, M.:
The stable and the real rank of $\mathcal{Z}$-absorbing $C^*$-algebras.
\textit{Internat. J. Math.} \textbf{15} (2004), no. 10, 1065--1084.

\bibitem{Ross1959}
Ross, K. A.:
A note on extending semicharacters on semigroups.
\textit{Proc. Amer. Math. Soc.} \textbf{10} (1959), 579--583.

\bibitem{Tamura1966}
Tamura, T.:
Notes on commutative archimedean semigroups. I.
\textit{Proc. Japan Acad.} \textbf{42} (1966), no. 1, 35--40.

\bibitem{TanArxivNote}
Tan, C.:
Detecting divisibility in uniquely divisible $\mathfrak{N}$-semigroups via homomorphisms to $\R_{>0}$.
Preprint (2026), arXiv:2609.32133.

\bibitem{Tarski1938}
Tarski, A.:
Algebraische Fassung des Ma{\ss}problems.
\textit{Fund. Math.} \textbf{31} (1938), 47--66.

\bibitem{TringaliMO}
{\raggedright Tringali, S.:
A semigroup with the property that $x^n = a$ has at least/exactly one solution.
MathOverflow (2012). URL: \texttt{https://mathoverflow.net/q/99235}.\par}

\bibitem{Wehrung1992}
Wehrung, F.:
Injective positively ordered monoids. I.
\textit{J. Pure Appl. Algebra} \textbf{83} (1992), no. 1, 43--82.

\end{thebibliography}
\end{document}